\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\ifdefined\XeTeXversion\else\usepackage[utf8]{inputenc}\fi
\usepackage{lmodern}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem,booktabs}
\usepackage{xcolor,fancyhdr}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,
 citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}

\hypersetup{pdftitle={Bounded Knapsack via Bounded Monotone Convolution},
 pdfauthor={Lin Chen, Jiayi Lian, Chang Xu, Guochuan Zhang}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ot}{\widetilde O}
\newcommand{\cB}{\mathcal B}
\newcommand{\va}{\mathbf a}
\newcommand{\tr}{\mathsf T}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\poly}{poly}

\allowdisplaybreaks[2]
\setlist{itemsep=2pt,topsep=4pt}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{Section \thesection}}
\renewcommand{\subsectionmark}[1]{\markright{Section \thesection}}
\begin{document}

\title{Bounded Knapsack via Bounded Monotone Convolution}
\author{Lin Chen, Jiayi Lian, Chang Xu, Guochuan Zhang\thanks{\{chenlin198662,jiayilian,xc\_,zgc\}@zju.edu.cn. Zhejiang University.}}
\date{\today}
\maketitle

\begin{abstract}
We give a deterministic algorithm for bounded knapsack with $n$ item
types and binary-encoded multiplicities. For every fixed $\eps>0$,
the algorithm returns optimal item counts in worst-case time
\[
 \Ot_\eps\bigl(n+1+(w_{\max}+p_{\max})^{3/2+\eps}\bigr)
\]
up to polynomial factors in the bit length of the input numbers.
Here $w_{\max}$ and $p_{\max}$ are the largest weight and profit of
any single item. 

We reduce bounded knapsack to bounded monotone $(\max,+)$-convolution.
Suppose we can compute all convolution values in time
$\Ot(N^\beta)$ for two nondecreasing
integer arrays of length $N$ with entries in $[0,N]$, where
$1\le\beta\le2$. Then the exponent of $w_{\max}+p_{\max}$ is
$\beta+\eps$.

The main difficulty is that the geometric recursion for bounded
integer programming relies on exact sums, whereas a monotone table
may favor a packing that leaves part of its budget unused. We use
two certificates for each target. An integral packing that earns
enough profit within budget lets us recover a solution. A fractional
packing realizes the exact sum needed to bound the size of the
next table.
For one capacity, the convolution inputs over the entire search have
total length $\Ot_\eps((w_{\max}+p_{\max})^{1+\eps})$ when all
calls return correct values. Each input has range at most its length.
\end{abstract}

\section*{AI Statement}
AI assistance was used to combine earlier drafts on bounded integer
programming and bounded knapsack, reorganize the proofs, and prepare
the present paper and its companion~\cite{CLMZip} as separate manuscripts.
AI assistance was also used to revise the technical overview and notation.

\clearpage
\begingroup
\linespread{0.92}\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Introduction}
\label{E:sec1}

An instance of bounded knapsack specifies a capacity $C$ and $n$
item types. Type $i$ has $u_i$ available copies, each of weight
$w_i$ and profit $p_i$. All input numbers are nonnegative integers
given in binary. We seek integer counts $0\le x_i\le u_i$
that maximize $\sum_i p_ix_i$ subject to $\sum_i w_ix_i\le C$.
Setting every $u_i$ to one gives $0$--$1$ knapsack.

For $C\ge1$, the classical dynamic program solves $0$--$1$ knapsack
in $O(nC)$ time~\cite{Bellman57}. Pferschy~\cite{Pferschy99} achieved
the same bound for bounded knapsack, with $n$ counting types even
when the multiplicities are large. The dependence on $C$ can still
make the table exponentially large in the input length. Consider a
single type with $w_1=p_1=1$ and $u_1=C$. The instance takes only
$O(\log(C+2))$ bits to describe, yet the table has $C+1$ entries.
Indexing the table by profit leaves the same problem, since the
optimal profit is also $C$.

This example motivates measuring the running time in terms of the
largest weight and profit of a \emph{single} item,
\[
 w_{\max}=\max_i w_i,\qquad p_{\max}=\max_i p_i.
\]
Depending on which parameter is smaller, Bringmann's deterministic
algorithms~\cite[Theorems~1 and~2]{Bringmann24} solve bounded
knapsack in time
\[
       \Ot(n+w_{\max}^2) \qquad\text{or}\qquad \Ot(n+p_{\max}^2).
\]
Here $\Ot$ hides logarithmic factors. In informal bounds we also
omit polynomial factors in the bit length of the input numbers.
Zhou~\cite{Zhou26} subsequently used general $(\min,+)$-convolution
to obtain randomized subquadratic bounds for both parameters.
For each parameter, the one-equation case of the companion
paper~\cite[Corollary~1.2]{CLMZip} gives a deterministic exponent
of $1.99986$ and a randomized exponent of $1.9602$ with error
probability at most $1/3$.

Choosing the better of the weight and profit bounds exploits only
the smaller of $w_{\max}$ and $p_{\max}$. \emph{Can we improve the
exponent when both parameters are small?}

We give a deterministic algorithm that returns optimal counts in time
\[
             \Ot_\eps\bigl(n+(w_{\max}+p_{\max})^{3/2+\eps}\bigr)
\]
for every fixed $\eps>0$. To see the gain, consider a $0$--$1$
instance with $n$ items, weights and profits in $[n,2n]$, and
capacity $n^2$. The capacity dynamic program takes cubic time.
Bringmann's algorithms take $\Ot(n^2)$ time, and ours takes
$\Ot_\eps(n^{3/2+\eps})$. When the two maxima differ widely, a
single-parameter algorithm can still be faster.

\subsection{From knapsack to bounded monotone convolution}\label{E:model}

Split the item types into two disjoint groups. Let $f(a)$ and $g(b)$
be the maximum profits the two groups can earn separately at
capacities $a$ and $b$. Allocating a total capacity of $t$ between
the groups gives the maximum profit
\[
                      \max_{a+b=t}\{f(a)+g(b)\}.
\]
This is a $(\max,+)$-convolution. Both arrays are nondecreasing
because extra capacity can always go unused.

Fast bounded monotone convolution requires control over both the length
of each array and its \emph{range}, the difference between its
largest and smallest entries. A full profit table has $C+1$
entries, and even a short table can have large range. A single
item of weight one and profit $p_{\max}$ gives the two entries
$0,p_{\max}$ at capacities zero and one.

We use local tables whose ranges never exceed their individual
lengths. For every fixed $\eta>0$, the total input length over the
entire search is $\Ot_\eta((w_{\max}+p_{\max})^{1+\eta})$ when all
calls return correct values (Lemma~\ref{lin:length}). Thus we can
use the following primitive even for the shortest tables.

\begin{definition}[Bounded monotone convolution]\label{lin:primitive}
Given two nondecreasing integer arrays $A,B$ of length $N$ with
entries in $[0,N]$, compute all values
\[
 (A\oplus B)[k]=\max_{i+j=k}(A[i]+B[j]),\qquad 0\le k\le 2N-2 .
\]
Indices start at zero. The algorithm need not return a maximizing
pair. It has exponent $\beta$ if its worst-case running time is
$\Ot(N^\beta)$ on words of $O(\log(N+2))$ bits. On each input, the
error bound applies to the entire output array.
\end{definition}

By Lemma~\ref{lin:padding}, the same exponent suffices for arrays
of unequal lengths at most $N$ and ranges $O(N)$. Reversing and
negating both inputs and the output interchanges $(\min,+)$ and
$(\max,+)$ while preserving monotonicity and range.

\paragraph{Input conventions.}
For an empty list, we set both maxima to zero. We discard types of
zero profit and take every available copy of each profitable type
of weight zero. If no types remain, these choices are optimal.
Otherwise $w_{\max}+p_{\max}\ge2$.

A knapsack algorithm must return optimal counts. An error bound
$p_{\rm err}$ means that it does so with probability at least
$1-p_{\rm err}$ on every input. Let
$\cB\ge\log(n+w_{\max}+p_{\max}+2)$ bound the bit length of every
input number, including the capacity and the multiplicities.
Subscripts on $\Ot$ indicate dependence on fixed parameters.

\subsection{Main results}

\begin{theorem}[Knapsack via bounded monotone convolution]\label{E:main}
Fix $1\le\beta\le2$ and $0\le p_{\rm err}<1$. Suppose bounded
monotone $(\max,+)$-convolution (Definition~\ref{lin:primitive})
admits an algorithm with exponent $\beta$ and error probability
at most~$p_{\rm err}$. Then for every fixed $\eps>0$, bounded
knapsack can be solved in worst-case time
\begin{equation}\label{E:main-bound}
 \Ot_{\beta,\eps,p_{\rm err}}\Bigl(n+1+(w_{\max}+p_{\max})^{\beta+\eps}\Bigr)\poly_{\eps}(\cB)
\end{equation}
with error probability at most $p_{\rm err}$. This bound holds
for arbitrary finite multiplicities, including $0$--$1$ knapsack.
The reduction preserves determinism. With a Las Vegas convolution
algorithm, it gives a Las Vegas knapsack algorithm with the same
time bound in expectation. In either case, the $\eps$ in the
exponent absorbs any extra factor of $N^{o(1)}$ in the convolution
time.
\end{theorem}

\begin{corollary}[Explicit running time]\label{E:explicit}
For every fixed $\eps>0$, bounded knapsack can be solved
deterministically in worst-case time
\begin{equation}\label{E:explicit-bound}
 \Ot_\eps\bigl(n+1+(w_{\max}+p_{\max})^{3/2+\eps}\bigr)\poly_\eps(\cB).
\end{equation}
A Las Vegas algorithm achieves the same bound in expectation.
\end{corollary}

For unbounded knapsack, Bringmann and Cassis~\cite[Theorem~10]{BC22}
achieved the exponent of bounded monotone convolution on
$w_{\max}+p_{\max}$. Unlimited supplies let them convolve a profit
table with itself. If only one copy of an item is available, this
operation could select it twice.
Theorem~\ref{E:main} matches their exponent up to $\eps$ while
respecting every multiplicity bound.

\paragraph{Several capacities.}
In $d$-dimensional bounded knapsack, each type has a weight vector
$w_i\in\Z_{\ge0}^d$, a profit $p_i$, and a binary-encoded
multiplicity $u_i$. The constraint $\sum_i w_ix_i\le C$ holds
componentwise. We set $w_{\max}=\max_i\norm{w_i}_\infty$ and
$p_{\max}=\max_i p_i$.

\begin{theorem}[Fixed-dimensional bounded knapsack]\label{E:multi}
Under the assumptions of Theorem~\ref{E:main}, for every fixed
$d\ge1$ and $\eps>0$, optimal counts for $d$-dimensional bounded
knapsack can be found in time
\begin{equation}\label{E:multi-time}
 \Ot_{d,\beta,\eps,p_{\rm err}}\bigl(n+1+(w_{\max}+p_{\max})^{\min\{d\beta,d+1\}+\eps}\bigr)
 \poly_{d,\eps}(\cB).
\end{equation}
The probability and running-time guarantees of Theorem~\ref{E:main}
apply. In particular, the deterministic and Las Vegas bounds both
have exponent $\min\{3d/2,d+1\}+\eps$.
\end{theorem}

\subsection{Technical overview}\label{kp:overview}

To prove Theorem~\ref{E:main}, we need short tables whose ranges
never exceed their lengths. Yet for a single item of weight $4$
and profit $6$, the two entries at capacities $3$ and $4$ already
span a range of six.

We spread this jump over six steps by charging for both weight
and profit. A packing's \emph{score} is the smaller of its profit
and the budget left after paying for its weight. Our item scores
zero at budget $4$, one at budget $5$, and six at budget~$10$.
Each extra unit of budget raises any packing's score by at most
one, so the maximum over all packings has range at most $N-1$ on
$N$ consecutive budgets. Since both charges add across disjoint
groups, their score tables still combine by $(\max,+)$-convolution.

A binary search for the optimal profit needs just the entry at
budget $C+V$ to test each threshold $V$, since
\[
 \min\{\text{profit},\,C+V-\text{weight}\}\ge V
 \quad\Longleftrightarrow\quad
 \text{weight}\le C\ \text{ and }\ \text{profit}\ge V .
\]
To avoid tabulating all smaller budgets, we could use proximity
bounds as in earlier algorithms~\cite{CLMZ24,PolakRW21}. Some
optimum differs from the rounded greedy packing by at most
$2w_{\max}$ copies~\cite[Lemma~2.1]{PolakRW21}. These copies
weigh at most $2w_{\max}^2$ in total, so tabulating the full
range can still take quadratic time. We need a finer bound
on the changes that matter in a \emph{single} merge.

The geometric recursion of Chen, Mao, and Zhang
(CMZ)~\cite{CMZ26,CMZ26b} gives such a bound for an \emph{exact}
target sum. To apply it, we require weight and profit to sum
to $C+V$. Slack items let any successful packing attain totals
$(C,V)$ by filling unused capacity and discarding excess profit.
Conversely, at this sum a profit of at least $V$ implies a weight
of at most $C$, and removing the slacks preserves both bounds.

Starting at $C+V$, the recursion sets aside one group of items
at a time. At a parent target $t$, choosing items of sum $t-u$
from the group leaves target $u$ for the remaining items. The
more profit we earn from the group, the less we need from the
remainder. Computing the minimum remaining profit requirement
for each child target $u$ is a \emph{transfer}. The companion
paper~\cite[Theorem~9.1 and Lemma~9.5]{CLMZip} uses general
convolution to perform transfers
for many parent targets at once.

To see which entries a transfer needs, take an integral packing
that meets the profit requirement at $t$ and a fractional packing
of maximum profit at $t$. Exchanging their choices on \emph{any
subset} of the group changes their sums to $t+z$ and $t-z$ while
preserving their combined profit. The optimal fractional profits
at these two sums must therefore average at least the required
profit. This test lets us bound every partial displacement as
we build the table, even if later changes cancel it.

The child inherits this restriction. If $z$ passes the test at
$u$, extend the two fractional packings at $u+z$ and $u-z$ by
the choice of sum $t-u$ that determined the child's requirement.
Their sums become $t+z$ and $t-z$, and their average profit meets
the parent's requirement. Thus $z$ passes the test at $t$ as
well~\cite[Appendix~B.2]{CLMZip}.
Enlarging the displacement region by a factor of three lets CMZ
handle nearby targets together~\cite[Lemma~6.3]{CMZ26b}. Since
each item contributes at most $w_{\max}+p_{\max}$ in absolute
value to our sum, the decision theorem of the companion
paper~\cite[Theorem~4.1]{CLMZip} bounds the total number of local
table positions by $\Ot_\eta((w_{\max}+p_{\max})^{1+\eta})$
for any fixed $\eta>0$.

This argument relies on adding exactly $t-u$ to both sums. Yet
profits at exact sums can have gaps and decreases. To make the
table monotone, we would like to keep the best score attainable
with \emph{at most} $t-u$ units of budget. Leaving $\rho$ units
unused is harmless for recovery, but the two sums are now
centered at $t-\rho$ and no longer certify the displacement
at $t$. The recursion may already have fixed the slack items
needed to restore the midpoint.

To restore the midpoint, we need only extend two fractional
packings. We can therefore use two certificates for
$u$~\cite[Section~4 and Eq.~(6.1)]{CLMZip}. We keep the integral choice for
recovery and find a fractional choice of sum $t-u$ for the
exchange test. Imposing the larger of their two profit requirements
preserves every required exact split, since the split itself is
a candidate for both certificates (Section~\ref{E:certs}).

The local linear programming method of~\cite[Theorem~5.1]{CLMZip} computes the
fractional certificates for all child targets at once. For the
integral certificates, we use the local bound on how many copies
must change relative to a reference choice. It lets us construct
a small family of colorings such that, for each required set of
changes, some coloring assigns distinct colors to the affected
copies. We process each color once and allow at most one change
of that color, so no copy is reused. Each update convolves the
previous scores with the profit changes available in the new color.

Our range bound, however, assumed consecutive budgets. If a
local table puts budgets $4$ and $10$ next to each other, our
item's score again jumps from zero to six. To control such jumps,
we subtract the linear trend in profit given by a supporting
price at the fractional optimum. By linearity, all exact splits
of a target receive the same adjustment.

At this price, the reference choice maximizes adjusted profit
for each copy, so every change incurs a nonnegative loss.
The gap $g$ between the fractional optimum and the required
profit therefore limits the loss at every intermediate step.
We show that the adjusted scores of all required partial choices
lie in an interval of width $O(1+g)$. We can thus discard lower
scores and cap higher ones while preserving the score needed at
each step.

For small $g$, we can afford a block of this width per table
position. For large $g$, many positions must share a block.
Since the integral certificate permits unused budget, we can
group positions by increasing budget as long as all other
coordinates stay fixed. Extra slack items of weights $1,2,4,\ldots$
preserve such a direction even when the recursion adds equations.
Each step along it saves one unit of budget. For large $g$, the
number of available steps grows at least linearly with $g$, so
we need proportionally fewer blocks.

Within each block, offsets encode the budget and prefix maxima
allow unused budget. Block numbers enforce exact addition in the
other coordinates. Shifting successive blocks upward by one block
length makes each input nondecreasing with range less than its
length (Section~\ref{lin:proof}).

Even after blocking and coloring, the total input length over
the search remains $\Ot_\eta((w_{\max}+p_{\max})^{1+\eta})$ on
exact replies. We recover counts from values alone by tracing a
successful path backward and scanning one diagonal per update
for a maximizing pair. These scans take linear time in the total
length. Since $\beta\ge1$, raising that length to the power
$\beta$ bounds the total convolution time up to logarithmic
factors. Choosing $\eta$ sufficiently small gives the exponent
$\beta+\eps$ in Theorem~\ref{E:main} (Section~\ref{kp:proofs}).

\subsection{Related work}

\subsubsection{Knapsack under other parameterizations}

\paragraph{Capacity, optimum, and distinct weights.}
The classical capacity dynamic program~\cite{Bellman57} extends to
bounded knapsack without expanding the multiplicities~\cite{Pferschy99}.
Let $f_i(t)$ be the maximum profit attainable at capacity $t$ using
the first $i$ types. Starting from $f_0(t)=0$, we compute
\[
 f_i(t)=\max_{\substack{0\le x\le u_i\\xw_i\le t}}
           \{f_{i-1}(t-xw_i)+xp_i\}.
\]
A zero-weight type adds $u_ip_i$ to every entry. For $w_i>0$, fix
a residue $r$ modulo $w_i$. Substituting $j=k-x$ shows that
$f_i(r+kw_i)-kp_i$ is the maximum of $f_{i-1}(r+jw_i)-jp_i$
over $\max\{0,k-u_i\}\le j\le k$. A deque maintains this sliding
maximum in constant amortized time per entry. Processing one type
therefore takes $O(C+1)$ time regardless of $u_i$.

For $0$--$1$ knapsack, let $\mathrm{OPT}$ denote the optimal profit.
Storing the minimum weight needed to reach each profit threshold
gives a running time of $O(n(\mathrm{OPT}+1))$~\cite{Bellman57,BC22}.
Axiotis and Tzamos~\cite{AT19} exploited repeated weights. Within
one weight class, the best profit from taking $j$ items is the sum
of the $j$ largest profits, a concave function of $j$. After
grouping and sorting, this gives $O(C)$ time per distinct weight.

Bringmann and Cassis~\cite{BC22} used bounded monotone convolution to solve
$0$--$1$ knapsack in randomized time
$\Ot(n+(C+\mathrm{OPT})^{3/2})$. Bringmann, D\"urr, and
Polak~\cite{BDP24} obtained the randomized bounds
\[
        \Ot(n+C\sqrt{p_{\max}}) \qquad\text{and}\qquad
        \Ot(n+\mathrm{OPT}\sqrt{w_{\max}}).
\]
In our example with weights and profits in $[n,2n]$ and $C=n^2$,
any $\floor{n/2}$ items fit. Thus $\mathrm{OPT}=\Theta(n^2)$,
and both bounds give $\Ot(n^{5/2})$.

\paragraph{Maximum weight or maximum profit.}
For bounded knapsack, Polak, Rohwedder, and W\k{e}grzycki~\cite{PolakRW21}
obtained a running time of $O(n+w_{\max}^3)$. Chen, Lian, Mao, and
Zhang~\cite{CLMZ24} tightened the proximity bounds between greedy
and optimal solutions, improving the time to $\Ot(n+w_{\max}^{12/5})$.
Bringmann~\cite{Bringmann24} achieved $\Ot(n+w_{\max}^2)$ for
bounded knapsack. Jin~\cite{Jin24} independently obtained the same
bound for $0$--$1$ knapsack.

One can exchange the roles of weight and profit by considering
the copies \emph{omitted} from the knapsack. To earn at least $V$,
we may omit copies of total profit at most $\sum_i u_ip_i-V$.
Maximize the weight omitted under this constraint and subtract
it from $\sum_i u_iw_i$. The result is the minimum weight needed
to earn at least $V$. Binary search on $V$ thus converts a running
time bound in $w_{\max}$ into one in
$p_{\max}$~\cite[Section~4]{PolakRW21}.

\paragraph{Both item parameters.}
For $0$--$1$ knapsack, Pisinger~\cite{Pisinger99} gave an
$O(nw_{\max}p_{\max})$ algorithm. Bringmann and Cassis~\cite{BC23}
used near-convex convolution to obtain randomized bounds of
$\Ot(nw_{\max}p_{\max}^{2/3})$ and $\Ot(np_{\max}w_{\max}^{2/3})$.
In both bounds $n$ enters multiplicatively. In Theorem~\ref{E:main}
it enters additively and counts types even when the multiplicities
are given in binary.

\subsubsection{\texorpdfstring{$(\min,+)$-convolution}{(min,+)-convolution}}

\paragraph{General inputs.}
Cygan, Mucha, W\k{e}grzycki, and W{\l}odarczyk~\cite[Theorem~2]{CMWW}
proved the following equivalence when randomization is allowed.
Integer $(\min,+)$-convolution admits a truly subquadratic algorithm
in the array length if and only if $0$--$1$ knapsack admits one
in $n+C$. The same equivalence holds for unbounded knapsack.
The 3SUM result of Alman and Vassilevska Williams~\cite{AVW26}
implies a truly subquadratic algorithm for general integer
$(\min,+)$-convolution. In a model that allows addition and
comparison of real inputs, Liu~\cite[Theorem~1.1]{Liu26} reports
a deterministic $O(N^{1.8340})$ algorithm.

\paragraph{General convolution in bounded knapsack.}
Zhou~\cite[Corollary~1.2]{Zhou26} combined integer convolution
with the geometric recursion of Chen, Mao, and Zhang~\cite{CMZ26,CMZ26b}.
For input numbers polynomially bounded in $n+\min\{w_{\max},p_{\max}\}$,
the resulting algorithm runs in time
$\Ot(n+\min\{w_{\max},p_{\max}\}^{1.961})$ with high probability.

More generally, suppose integer $(\min,+)$-convolution with an
attaining pair for each finite output takes $\Ot(N^\rho)$ time
up to polynomial factors in the bit length of the entries, where
$1\le\rho\le2$. With one equation, the reduction of Chen, Lian,
Mao, and Zhang~\cite[Theorem~1.1]{CLMZip} gives a running time of
$\Ot_\eps(n+(2+w_{\max})^{\rho+\eps})$ for bounded knapsack.
Indeed, a single slack variable gives the equation
$\sum_i w_ix_i+s=C$ with $0\le s\le C$. Considering the omitted
copies gives the analogous bound in $p_{\max}$.

Following Zhou~\cite{Zhou26}, Chen, Lian, Mao, and Zhang charge
work by source and merge arithmetic restrictions within each phase.
We use their decision theorem~\cite[Theorem~4.1]{CLMZip}, together
with their local linear programming (LP) tables and procedure for
reporting affordable offsets~\cite[Theorem~5.1 and Lemma~5.9]{CLMZip}. Section~\ref{lin:mass} bounds the
total input length of our bounded monotone convolutions.

\paragraph{Monotone inputs.}
For nondecreasing arrays of length $N$ and range $O(N)$, Chan
and Lewenstein~\cite[Corollary~3.3]{CL15} gave truly subquadratic
algorithms. Chi, Duan, Xie, and Zhang~\cite{CDXZ22} reduced the
expected time to $\Ot(N^{3/2})$. Bringmann, D\"urr, and
Polak~\cite[Appendix~B, Theorem~43 and proof of Theorem~7]{BDP24} allowed
the range $R$ to vary independently of the length, giving a
Las Vegas bound of $\Ot(N\sqrt{R+1})$.
For the linear range we need here, Jin, Park, Saha, and
Xu~\cite[Theorem~3]{JPSX26} obtained deterministic time
$N^{3/2+o(1)}$.

The range restriction also affects how we recover a packing.
For general integer arrays, replacing $A[i]$ by $NA[i]+i$ and
$B[j]$ by $NB[j]$ encodes a maximizing index in each
$(\max,+)$-convolution value. This encoding can increase the
range from $O(N)$ to $\Theta(N^2)$. We avoid this increase by recovering
indices only along a successful path.

\subsection{Paper organization}

Section~\ref{E:onerow} reduces bounded knapsack to profit threshold
tests and states the conditions a transfer must satisfy in the CMZ
recursion. Section~\ref{E:certs} constructs the integral certificate
for recovery and the fractional certificate for proximity.
Section~\ref{lin:proof} implements the integral tables by bounded monotone
convolution with linear range in every call. In
Section~\ref{kp:proofs} we recover optimal counts and bound the
total input length, proving Theorem~\ref{E:main} and
Corollary~\ref{E:explicit}. Appendix~\ref{E:multidim} extends the
reduction to several capacities and proves Theorem~\ref{E:multi}.

\section{From one capacity to local queries}\label{E:onerow}

We reduce each profit threshold test to an integer program with
one equation. The CMZ recursion then passes queries to successively
smaller pools of items.

\subsection{The threshold test}\label{E:sec2}

After the preprocessing in Section~\ref{E:model}, fill the knapsack
in decreasing order of $p_i/w_i$, taking whole runs whenever possible.
This gives the fractional optimum $F(C)$. Rounding down the only
possible fractional count gives a feasible prefix of profit
$p_{\rm floor}$. We keep its counts and test only integer thresholds
\[
        p_{\rm floor}<V\le\floor{F(C)}.
\]
Since $F(C)-p_{\rm floor}\le p_{\max}$, binary search needs
$O(\log(p_{\max}+2))$ tests.

To test whether we can earn at least $V>0$ within the remaining
capacity $C$, add $C$ copies of the slack type $(1,0)$ and
$\sum_i u_i p_i$ copies of $(0,-1)$. We require the resulting
weight $w$ and profit $p$ to satisfy
\begin{equation}\label{kp:threshold}
        w+p=C+V,\qquad -p<-V+\tfrac12 .
\end{equation}
A feasible packing of profit at least $V$ attains totals $(C,V)$
after we fill unused capacity with the first slack type and discard
excess profit with the second. Conversely, integrality and the strict
inequality give $p\ge V$, so the equation gives $w=C+V-p\le C$.
Removing the slacks preserves both bounds.

Item $i$ has coefficient $w_i+p_i$ and raw cost $-p_i$. The slacks
have coefficients $1$ and $-1$, so the coefficient bound is
independent of $C$, $V$, and the multiplicities.

\paragraph{Compressing a threshold test.}
Minimize $-p$ over the box constraints and $w+p=C+V$, treating
the strict inequality in~\eqref{kp:threshold} as a test on the
optimum. To solve the linear relaxation, complement variables with
negative coefficients and adjust the right-hand side. Reject an
infeasible target. Otherwise, fill the row in increasing order of
cost per unit of row sum. Undo the complements and round the
optimal vertex down to counts $q_i$.

Relative to $q_i$, a forward unit adds $(w_i,p_i)$ and a backward
unit adds $(-w_i,-p_i)$. This convention also applies to slacks.
We call these units \emph{labels}. Selecting $y_i^+$ forward
and $y_i^-$ backward labels of type $i$ gives
\begin{equation}\label{kp:counts}
 x_i=q_i+y_i^+-y_i^-,
 \qquad 0\le y_i^+\le u_i-q_i,\qquad 0\le y_i^-\le q_i.
\end{equation}
The following lemma lets us keep only the cheapest labels for
each signed column.

\begin{lemma}[Compressed retention, {\cite[Lemma~3.1 and its proof]{CLMZip}}]
\label{kp:kernel}
Consider a bounded integer program with $k$ equality rows, integral
costs, and nonzero integral columns whose coordinates have absolute
value at most $w_{\max}+p_{\max}$. Form the forward and backward
labels of~\eqref{kp:counts} at an optimal LP vertex. For each signed
column, keep the cheapest
\[
               (k+1)\bigl(2k(w_{\max}+p_{\max})+1\bigr)^k
\]
labels, or all of them if fewer are available. For each fractional
count, mark one forward unit and break cost ties in favor of marked
units. This rule preserves feasibility and the optimal cost relative
to the rounded counts. With $T$ occupied signed columns, preparing
the sorted runs takes $\Ot_k(n+T)$ operations up to bit factors.
\end{lemma}

In one row there are at most $2(w_{\max}+p_{\max})$ distinct signed
coefficients. For $k=1$, Lemma~\ref{kp:kernel} retains at most
$4(w_{\max}+p_{\max})+2$ labels per coefficient.

\paragraph{Extra slack for the integral tables.}
After compression, we add $64(w_{\max}+p_{\max})$ copies of each type
\[
 (s,0)\quad\text{for every power of two }1\le s\le w_{\max}+p_{\max},
 \qquad (0,-1)\quad\text{at unit size only}.
\]
These runs provide a direction along which the tables can leave
budget unused (Lemma~\ref{lin:axis}). They preserve the coefficient
bound and all earlier solutions. Removing the extra slacks from
a new solution can only decrease weight or increase profit.
We store all $O((w_{\max}+p_{\max})^2)$ labels in sorted runs
prepared in $\Ot(n+w_{\max}+p_{\max})\poly(\cB)$ time.

\subsection{One objective throughout the recursion}\label{kp:tools}

We complement variables with negative columns once, recording the
rounded counts and complement constants in a fixed outside
assignment $X_0$. In these permanent orientations, the remaining
labels must attain target $t_0$ at cost strictly below $s_0$, where
\[
 t_0=C+V-w(X_0)-p(X_0),\qquad s_0=-V+\tfrac12+p(X_0).
\]
We write $p_i$ for the signed profit of label $i$ in this orientation.
After adding all extra runs, we perturb the costs to break ties
consistently throughout the recursion.

\begin{lemma}[Common objective, {\cite[Sections~3.2 and~10.3]{CLMZip}}]
\label{kp:objective}
Fix the number $k$ of initial rows and the recursion parameter
$0<\delta<1$. Within each permanent column type, order the
identifiers by nondecreasing integral cost. There are dyadic
perturbations $e_i\ge0$ with total sum below $1/8$ such that the
costs $c_i^\ast=c_i+e_i$ have the following properties.
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=*]
\item Integral selections pass the same strict tests at integer and
half-integer thresholds as under the original costs.
\item In every pool of the recursion, the columns tight at a common
supporting price are linearly independent. This remains true after
endpoint flips and subtraction of a linear price.
\item The common denominator takes
$O_{k,\delta}(\log(w_{\max}+p_{\max}+2))$ bits. Prefix sums of the
perturbations on a run reduce to fixed-degree power sums.
\end{enumerate}
\end{lemma}

We use the dyadic normalization in~\cite[Section~3.2]{CLMZip}
with raw costs $c_i=-p_i$, counting the extra slack runs in the
number of labels. The half-integer case of Lemma~\ref{kp:objective}
follows because every unperturbed integral cost is an integer and
the total perturbation is less than $1/8$.
For any full assignment $Y$ on a subset of the permanent labels,
even a fractional one, we have
\begin{equation}\label{kp:nonneg}
                 c^\ast(Y)\ge -p(Y).
\end{equation}
Here the permanent orientation matters. Flipping a label back
to zero changes its perturbation by $-e_i$, but the perturbation
of a full assignment is always nonnegative.

Labels of each oriented column type receive consecutive identifiers
in cost order, with ties broken by run. The immutable views
of~\cite[Section~3.3]{CLMZip} support rank, selection, deletion,
and prefix totals in polylogarithmic time up to bit factors.
Restrictions and reversals preserve these operations. Surviving labels
of one type retain a common column after a lift~\cite[Lemma~E.10]{CLMZip}.

\begin{lemma}[Grouped LP, {\cite[Lemma~3.3]{CLMZip}}]
\label{kp:grouped}
Given $T_I$ sorted cost profiles with the access operations above,
binary-encoded multiplicities and a fixed number of equations of
rank $r$, the box-constrained LP
at a rational target can be solved exactly in
$\Ot(T_I+1)\poly(\cB)$ time. The algorithm reports infeasibility or
returns an optimal price and a basic witness given by endpoint
prefixes and at most $r$ fractional labels. In the original bounded
LP with one record per run, at most $r$ counts are nonintegral
at a basic optimum.
\end{lemma}

We use Lemma~\ref{kp:grouped} to recompute the fractional optimum
after orientation and perturbation. The price and basic assignment
also give the totals needed for a transfer.

\subsection{Queries and changes of coordinates}\label{kp:coordinates}

A query $(t,s)$ on a pool $I$ asks for a selection with column sum
exactly $t$ and cost strictly below the \emph{allowance} $s$.
A transfer from $I$ to $J\subseteq I$ divides an assignment into
three parts.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Choice & Labels & Role in recovery\\
\midrule
$X$ & outside $I$ & recorded before this transfer\\
$Y$ & in $I\setminus J$ & chosen at this transfer\\
$Z$ & in $J$ & supplied by a solution of the new query\\
\bottomrule
\end{tabular}
\end{center}
For any selection $Y$, we write $w(Y)$ and $p(Y)$ for its signed
weight and profit. In matrix products we identify a selection with
its incidence vector. We use $u$ for a residual target and $u_i$
for the multiplicity of type $i$.

\paragraph{Coordinates at an anchor.}
The recursion groups nearby queries around an anchor $v=(t_v,s_v)$.
For the current matrix $A_I$ with columns $\va_i$, write
$P_I=\conv\{\pm\va_i:i\in I\}$. Let $f_I(t)$ be the minimum cost of
a fractional selection at $t$, with value $+\infty$ outside the
feasible region. The gap $g$ and the region $S_v$ of displacements
that pass the exchange test are given by
\[
 g=s_v-f_I(t_v)>0,\qquad
 S_v=\{z\in H_jP_I:f_I(t_v+z)+f_I(t_v-z)\le2s_v\}.
\]
Here $j$ is the arithmetic depth and $H_j$ is the clipping radius
from~\cite[Section~4.1]{CLMZip}.

Choose a supporting linear form $\operatorname{price}_v$ of $f_I$
at $t_v$. For each label choose the endpoint minimizing cost minus
price, choosing zero in a tie~\cite[Appendix~B.2]{CLMZip}. Write $x^0$ for
these preferred endpoints. A working variable records a flip away
from its endpoint. Its column $\bar\va_i$ is $\va_i$ or $-\va_i$,
and its cost $\bar c_i$ is the signed change in $c_i^\ast$ minus
$\operatorname{price}_v(\bar\va_i)$.

The working costs are nonnegative and the fractional optimum at
$\bar t_v=t_v-A_Ix^0$ is zero. A source query $(t_\alpha,s_\alpha)$
assigned to this anchor has displacement $d_\alpha=t_\alpha-t_v$
and working allowance $\bar s_\alpha$ satisfying
\[
 \bar s_\alpha=s_\alpha-f_I(t_v)-\operatorname{price}_v(d_\alpha),
 \quad d_\alpha\in(\gamma/2)S_v,\quad
 0<\bar s_\alpha\le(1+\gamma)g .
\]
Here $\gamma$ is the grouping scale of~\cite[Section~4.1]{CLMZip}.
The displacement and allowance bounds follow from the anchor
assignment and normalization~\cite[Lemma~6.2 and Eq.~(D.2)]{CLMZip}.
Fixing a choice $Y$ on the removed labels gives an \emph{exact split}
with residual target and allowance on $J$
\begin{equation}\label{kp:split}
 \bigl(u,\bar s_\alpha-\bar c(Y)\bigr),\qquad
 u=\bar t_v+d_\alpha-\bar A_{I\setminus J}Y .
\end{equation}

Barred expressions use the flips of $Y$. In $p(Y),w(Y)$ and
$c^\ast(Y)$ we restore the permanent assignment, including fixed
endpoints. To return to stored coordinates on $J$, we replace $u$
by $A_Jx^0_J+u$ and add $c^\ast(x^0_J)+\operatorname{price}_v(u)$
to the allowance. For an exact split, the price terms cancel,
leaving the stored allowance $s_\alpha-c^\ast(Y)$. When an edge
adds an equation (a \emph{lift}), we use the projection onto the
old coordinates in these formulas and keep the full target for
the next query.

\subsection{The recursion and its cost}\label{kp:interface}

Each transfer request specifies the labels to remove, fixed choices,
a lattice box $\mathcal D$ of $M$ sites, and a window of admissible
targets. After translation, the box contains every $d_\alpha$ and
every required removal subsum~\cite[Lemma~7.1 and Proposition~7.4]{CLMZip}.

A transfer may offer at most one allowance $\bar s'(u)$ per target
in the prescribed window. It must meet three conditions.
\begin{enumerate}[label=\textnormal{(\Alph*)},leftmargin=*]
\item \textbf{Preservation.}
For every required split in~\eqref{kp:split}, the transfer must
offer $\bar s'(u)\ge\bar s_\alpha-\bar c(Y)$. This requirement
covers every split of a binary solution to an assigned query
that passes the branch tests.
\item \textbf{Recovery.}
Given any binary completion below the offered allowance, an
integral record must allow us to recover a valid solution to the
original threshold test.
\item \textbf{Geometry.}
Before choosing a supporting price at the child, the transfer must
supply a fractional predecessor $(q,y)$, called a \emph{donor},
satisfying
\begin{equation}\label{kp:donor}
\begin{aligned}
 q-\bar t_v&\in(\gamma/2)S_v,& y&\in[0,1]^{I\setminus J},\\
 u&=q-\bar A_{I\setminus J}y,&
 \bar s'(u)+\bar c_{I\setminus J}^{\tr}y&\le (1+\gamma)g .
\end{aligned}
\end{equation}
\end{enumerate}
Both records must respect the fixed choices. On a lift,
\eqref{kp:donor} uses the old coordinates~\cite[Eq.~(4.1)]{CLMZip}.
Section~\ref{E:sec9}
describes how to round and merge the offers in stored coordinates.

We state the bound for $k$ initial rows to cover the appendix.
Here $k=1$, although lifts may increase the rank. Fix $0<\delta<1$
and $\varkappa>0$.

\begin{theorem}[Certified transfers, {\cite[Theorem~4.1, case $\theta=1$]{CLMZip}}]
\label{kp:decision}
Start with the compressed profiles and common objective of
Sections~\ref{E:sec2} and~\ref{kp:tools}. Suppose the transfers
satisfy (A)--(C) and all replies are exact. With $k$ initial rows
and coefficients of magnitude at most $w_{\max}+p_{\max}$, the
recursion decides the threshold test and recovers a witness on
success. Over all requests, including unsuccessful ones,
\begin{equation}\label{kp:work}
\begin{aligned}
 \sum_{\rm requests}M
   &=\Ot\bigl((w_{\max}+p_{\max})^{k+k\delta+\varkappa}\bigr),\\
 \text{work outside transfers}
   &=\Ot\bigl((w_{\max}+p_{\max})^{k+(k+1)\delta+\varkappa}\bigr)\poly(\cB).
\end{aligned}
\end{equation}
We account separately for preparing the root and converting the
witness to original counts.
\end{theorem}

For a pool $I$ of rank $r$, let $\Lambda_I=A_I\Z^I$ and
$\Psi(I)=r!\vol_r(P_I)/(2^r\covol(\Lambda_I))$, with
$\Psi(I)=1$ at rank zero. The cited theorem bounds the
work in terms of this normalized volume at the root. In
\cite[Eq.~(4.2)]{CLMZip} we take $d=k$, $N=w_{\max}+p_{\max}$,
$\theta=1$ and $\sigma=\varkappa$. Enclosing
the columns in a cube gives
$\Psi({\rm root})=O_k((w_{\max}+p_{\max})^k)$. If the rank drops,
we first project onto independent coordinate axes. This preserves
normalized volume, and the projected lattice has covolume at
least one.

\begin{lemma}[Types and lattice boxes]
\label{kp:box}
A pool $I$ of positive rank $r$ has at most $(2^r+r)\Psi(I)$
distinct columns~\cite[Lemma~5.2(1)]{CMZ26b}. In a suitable
basis of $\Lambda_I$, its symmetric hull $P_I$ fits in a box
of integral half-widths
$q_j\ge1$ with $\prod_j(2q_j+1)=O_r(\Psi(I))$.
With $T_I$ column types, constructing this box takes
$\Ot_r(T_I+1)\poly_r(\cB)$ deterministic
time~\cite[Section~5.3, Eq.~(5.4)]{CLMZip}.
\end{lemma}

Each request uses lattice coordinates in which
$\mathcal D=\prod_i[-\Delta_i,\Delta_i]$ has integral half-widths
and $M=\prod_i(2\Delta_i+1)$ sites. We omit axes of zero width.
A fixed dilation covers every required subsum shifted by the
negative source displacement and increases the number of sites
by only a constant factor at fixed rank.
Henceforth $\mathcal D$ and $M$ denote the enlarged box and its
size. The tests for offering targets remain unchanged.

\subsection{How many labels can change?}\label{kp:branches}

A flip is \emph{free} if the branch leaves its choice to the
transfer. We now bound the number of free flips in a required
removal. The same branch rules will tell us which slack labels
survive in Lemma~\ref{lin:axis}.

\begin{lemma}[Rank and depth, {\cite[Lemma~4.3 and Section~10.3]{CLMZip}}]\label{kp:path}
With $k$ initial rows, every path has $O_{k,\delta}(1)$ lifts and
rank changes. The rank is bounded by a constant $D$ depending only
on $k,\delta$. At every node there is a lattice basis in which
column coordinates have magnitude
$O_{k,\delta}((w_{\max}+p_{\max})^k)$. Each path has at most
$\ell_{\max}=O_{k,\delta}(\log(w_{\max}+p_{\max}+2))$ edges,
including lifts.
\end{lemma}

Applying Lemma~\ref{kp:path} to the scale schedule
of~\cite[Section~4.1 and Eq.~(4.9)]{CLMZip} gives the following bounds on the
deletion parameter $\nu$, the reserve and outlier bound $k_0$,
the clipping radii, and the grouping scale.
\begin{equation}\label{lin:scales}
 \begin{gathered}
 \nu=\ceil{(w_{\max}+p_{\max})^\delta}\le k_0\le H_j\le H_0\le4H_j,\\
 H_0=\Ot_{k,\delta,\varkappa}((w_{\max}+p_{\max})^\delta),\qquad
 (1+\gamma)^{\ell_{\max}}<2 .
 \end{gathered}
\end{equation}
The last inequality follows from the choice
$\gamma=2^{-10}/(10000(\ell_{\max}+1))$ in
\cite[Section~4.1]{CLMZip}, where $\ell_{\max}$ is the path
bound denoted by $J$ there.

The bound on free flips depends on the type of step.
\begin{itemize}[leftmargin=*]
\item \emph{Thin steps, including rank loss.}
The reported span $\mathcal L_v$ contains $3S_v\cap\Lambda_I$, and the
parallelotope $R_v$ contains $S_v\cap\mathcal L_v$. The branch
fixes the choices for all tight labels, of which there are at
most $D$. Among the remaining labels, it retains every label with
$H_j\va_i\in R_v$. A required solution flips at most $3DH_j$ of
the free labels being removed. The box in
$\Lambda_I\cap\mathcal L_v$ covers $R_v$ and the required
subsums~\cite[Theorem~6.4 and Lemma~7.1]{CLMZip}.
\item \emph{Deep steps.}
Among the labels of working cost at most a chosen cutoff in
$[g/(128k_0),g/(64k_0)]$, form the union of all subpools whose
lattice survives any $3k_0$ deletions. We call this union the core. Its lattice
determines the next step~\cite[Lemma~7.2 and Proposition~7.4]{CLMZip}.

If the core lattice is a proper sublattice of $\Lambda_I$, keep
every label whose column belongs to it. At most $3k_0\ell_{\max}$
removed labels have working cost at most $g/(128k_0)$.
Otherwise the recursion either solves the anchor directly or
lifts the pool. In this case the core contains all labels of
cost at most $g/(128k_0)$. A lift removes at most $k_0$ outliers
and reserve labels in total and at most $\nu$ further labels from
the core~\cite[Lemma~7.3 and Section~E.2.4]{CLMZip}.

By~\cite[Lemma~E.9]{CLMZip}, the integer heights appended to
surviving columns satisfy
\begin{equation}\label{lin:shear}
       \abs{z_i-\lambda\va_i}\le 2F_D/\nu
\end{equation}
for a common linear form $\lambda$ and a rank-dependent constant
$F_D$. Reversing a column reverses its height as well
\cite[Lemma~E.10]{CLMZip}.
\end{itemize}

For a deep request we enlarge the box to contain $H_jP_I$.
Multiplying the half-widths in Lemma~\ref{kp:box} by $\ceil{H_j}$
gives $O_D(H_j^r\Psi(I))$ sites at rank $r$. The number of lattice
points in the anchor's inner window is $\Omega_D(\nu^r\Psi(I))$
by the proof of~\cite[Proposition~7.4]{CLMZip}. Since $H_j/\nu$
is polylogarithmic, we can charge the enlarged box to these points
and sum over all anchors as in~\cite[Lemmas~4.2 and~4.4]{CLMZip}.
Thus~\eqref{kp:work} still holds.

In a deep step the total working cost of a required removal is at
most $(1+\gamma)g$, so fewer than $128(1+\gamma)k_0$ flips cost
more than $g/(128k_0)$ each. Together with the bounds on cheaper
labels and on thin steps, this gives a uniform bound on the number
of free flips in any required removal,
\[
 K=\ceil{\max\{3DH_0,\,
    128(1+\gamma)k_0+\max\{3k_0\ell_{\max},k_0+\nu\}\}}
 =\Ot_{k,\delta,\varkappa}((w_{\max}+p_{\max})^\delta).
\]

\section{Two certificates for a transfer}\label{E:certs}

At each residual target $u$, an integral certificate guarantees
recovery even if the recorded choice leaves budget unused.
A fractional certificate supplies the exact predecessor needed for
the geometric argument. The certificates use the same candidate
labels but may choose different predecessors.

\subsection{The profit needed for recovery}\label{E:sec4}

Undo the price and endpoint translations. Every selection from $I$
at target $t$ has the same sum $\chi_I(t)$ of weight and profit.
This affine function projects away the added coordinates and
restores the fixed translations.

Its linear part $\pi$ is the original row at the root. We restrict
$\pi$ on passing to a subspace, ignore the new coordinate at a
lift, and compose with the inverse map at a change of basis.
Equivalently, specify the original signed row sums on independent
columns spanning the pool. By Lemma~\ref{kp:path} and Cramer's
rule, the coefficients have polynomial bit length.

The target $t$ leaves the outside selection $X$ a budget of
\[
                  b_I(t)=C+V-\chi_I(t).
\]
For $u$ in working coordinates, we undo the translation before
evaluating $b_J(u)$. The budget is \emph{nominal} because
$w(X)+p(X)$ need not equal it. To control both profit and weight,
we assign $X$ the score
\[
 h_X(b)=\min\{p(X),b-w(X)\},\qquad
 h\le h_X(b)\ \Longleftrightarrow\
      p(X)\ge h\ \text{ and }\ w(X)\le b-h.
\]
For example, the packing $(4,6)$ in Section~\ref{kp:overview}
scores $\min\{6,11-4\}=6$ at budget $11$. Since any remainder $Z$
at $t$ satisfies $w(Z)+p(Z)=\chi_I(t)$, we have
\begin{equation}\label{kp:join}
\begin{aligned}
 p(X)+p(Z)&\ge h_X(b_I(t))+p(Z),\\
 w(X)+w(Z)&\le C+V-\bigl(h_X(b_I(t))+p(Z)\bigr).
\end{aligned}
\end{equation}

For each stored query $(t,s)$ we maintain the invariant
\begin{equation}\label{kp:invariant}
              h_X(b_I(t))\ge s+V-\tfrac12 .
\end{equation}
The fixed outside assignment $X_0$ gives equality at the root.
If an integral remainder $Z$ satisfies $c^\ast(Z)<s$, then
\eqref{kp:nonneg} and~\eqref{kp:invariant} give
$h_X(b_I(t))+p(Z)>V-1/2$. By integrality and~\eqref{kp:join},
the combined selection earns at least $V$ and weighs at most $C$.

Thus the outside record at source $\alpha$ guarantees the score
\begin{equation}\label{lin:source}
                h_\alpha=\ceil{s_\alpha+V-\tfrac12}.
\end{equation}
Define $h_v$ by the same formula at the anchor. An exact
removal $Y$ leaves the new outside assignment a budget of
$b_J(u)=b_I(t_\alpha)+w(Y)+p(Y)$. Both terms in the minimum
defining the score thus change by $p(Y)$ when we add $Y$ to $X$.

At budget $b_J(u)$ the integral table must certify an attainable
lower bound $h_{\rm int}(u)\ge h_\alpha+p(Y)$ for every required
split leading to $u$. By~\eqref{kp:invariant}, the resulting upper
bound on the \emph{stored} allowance satisfies
\begin{equation}\label{kp:ceiling}
 -V+\tfrac12+h_{\rm int}(u)
   \ \ge\ s_\alpha+p(Y)\ \ge\ s_\alpha-c^\ast(Y).
\end{equation}
The last inequality follows from~\eqref{kp:nonneg} applied to the
entire removed assignment in its permanent orientation.

\subsection{The candidates and their positions}\label{kp:candidates}

Fix an anchor. Let $Y_0$ make the prescribed choices on the removed
labels and leave all free labels at their preferred endpoints.
Write $t_{\rm fixed}$ for its working displacement. Flipping a
free label $i$ adds the working column $\bar\va_i$ and changes
the raw profit by $\Delta p_i$. We index the entry for a residual
target $u$ by the position
\[
                   x=\bar t_v-t_{\rm fixed}-u .
\]
Let $Y$ be the removal obtained by flipping a set $S$ of free labels
in $Y_0$. By~\eqref{kp:split}, $Y$ gives an exact split from
source $\alpha$ to $u$ precisely when
$-d_\alpha+\sum_{i\in S}\bar\va_i=x$.

\paragraph{Selecting candidates.}
Discard free flips of working cost greater than $2g$ and those
whose directions lie outside the prescribed box or are excluded
by the branch. For each remaining working column keep the $K$
cheapest eligible copies, or all of them if fewer are available.

A required removal uses at most $K$ free flips of total working
cost at most $(1+\gamma)g<2g$. We can replace them column by column
with equally many of the cheapest eligible copies. At a fixed
column the price is constant and the total perturbation is below
$1/8$, so the cheapest copies give the largest integral profit
changes, up to ties. The replacement preserves every subsum vector
without increasing cost or decreasing profit.

There are at most $KM$ candidates. In a thin step we retrieve
copies using the reported directions and the sorted views of
Section~\ref{kp:tools}. Each working column projects to its original
signed column, which identifies the permanent type and orientation.
At a deep anchor we can scan all types, since Lemma~\ref{kp:box}
bounds their number by $O_D(\Psi(I))=O_D(M)$. These operations
take $\Ot(KM)$ time up to bit factors.

In a thin step we obtain $w(Y_0)$ and $p(Y_0)$ without scanning
the parent pool. Adjusting the tight labels in the basic LP witness
gives the totals at the preferred endpoints of the whole pool.
We subtract the totals for the reported retained types and apply
the prescribed choices.

\paragraph{What an entry certifies.}
An integer $a$ at position $x$ certifies a source $\alpha$ and
a set $S$ of distinct candidate flips satisfying
\begin{equation}\label{lin:record}
 \pi\left(-d_\alpha+\sum_{i\in S}\bar\va_i\right)\le\pi(x),
 \qquad a\le h_\alpha+\sum_{i\in S}\Delta p_i .
\end{equation}
The first inequality allows unused budget. Applying the flips in
$S$ to $Y_0$ gives a removal $Y$ with
\[
 b_I(t_\alpha)+w(Y)+p(Y)-b_J(u)
   =\pi\left(-d_\alpha+\sum_{i\in S}\bar\va_i-x\right).
\]
The right-hand side is nonpositive by~\eqref{lin:record}. The
new outside selection therefore earns at least $p(Y_0)+a$ and
weighs at most $b_J(u)-p(Y_0)-a$. We may set
$h_{\rm int}(u)=p(Y_0)+a$.
Section~\ref{lin:proof} constructs these entries and proves the
lower bound required by~\eqref{kp:ceiling}.

\subsection{An exact fractional predecessor}\label{E:sec8}

To reach $u$ exactly, we allow the predecessor to lie in the convex
hull of the source locations and the removal $y$ on $I\setminus J$
to be fractional. Fix the choices prescribed by the branch and set
discarded free flips to zero. For each candidate target $u$, solve
\begin{equation}\label{kp:donorLP}
\begin{aligned}
 \operatorname{minimize}\quad &\bar c_{I\setminus J}^{\tr}y\\
 \text{subject to}\quad &
   \bar A_{I\setminus J}y-\sum_\alpha\lambda_\alpha d_\alpha
                       =\bar t_v-u,\\
 &\sum_\alpha\lambda_\alpha=1,\qquad
   \lambda_\alpha\ge0,\qquad y\in[0,1]^{I\setminus J}.
\end{aligned}
\end{equation}
Subtract fixed contributions from the right-hand side and add
their cost back to the minimum. Discard infeasible entries. At
each feasible entry the working allowance is bounded above by
\[
             (1+\gamma)g-\min\bar c_{I\setminus J}^{\tr}y ,
\]
where the minimum is taken in~\eqref{kp:donorLP}.

For a required removal $Y$ from source $\alpha$, set
$\lambda_\alpha=1$. The copy replacement preserves the column sum
without increasing the cost, so the minimum is at most $\bar c(Y)$.
Since $\bar s_\alpha\le(1+\gamma)g$, the fractional bound is at
least $\bar s_\alpha-\bar c(Y)$.

For an optimizer $(y,\lambda)$, let
$q=\bar t_v+\sum_\alpha\lambda_\alpha d_\alpha$.
By convexity, $q-\bar t_v\in(\gamma/2)S_v$. The first constraint
ensures $u=q-\bar A_{I\setminus J}y$, and the allowance bound
implies the cost inequality in~\eqref{kp:donor}. Thus $(q,y)$
is a donor. We average only the source locations and fix the donor
before choosing the child's supporting price.

\begin{theorem}[Local LP table, {\cite[Theorem~5.1]{CLMZip}}]\label{kp:atlas}
Let $I$ have fixed rank $r\ge1$, nonzero columns of $T_I$ types
and variables in $[0,1]$. Assume the sorted profiles of
Section~\ref{kp:tools} are available, the rational costs have a
known common denominator of polynomial bit length, and the labels
tight at any price have independent columns. Let $\Lambda$ be a
lattice spanning the column space and containing the columns.
For a compact rational polytope $\mathcal W$ of constant description
complexity, the exact fractional optima at all targets in
$\mathcal W\cap\Lambda$ can be computed deterministically in time
\[
 \Ot_r\!\left(T_I+1+
      \frac{\vol_r(\mathcal W+6P_I)}{\covol(\Lambda)}\right)
 \poly_r(\cB).
\]
Each feasible entry includes a compressed basic witness and a
fixed number of additive totals. For each total the profiles must
supply prefix sums, and its coefficients must share a known
denominator of polynomial bit length.
\end{theorem}

\paragraph{One LP table for all targets.}
Without a source we make no offer. Otherwise we apply
Theorem~\ref{kp:atlas} on the integral grid to columns $(\bar\va_i,0)$ for
candidate flips and $(-d_\alpha,1)$ for sources. Source columns
have cost zero. After the fixed translations, the target is
$(x,1)$. The last row forces the nonnegative source variables to
sum to one, so each is at most one.

Let $H$ be the span of the augmented columns and $\Lambda$ the
request lattice. We reject targets outside $H$ and use the lattice
$(\Lambda\times\Z)\cap H$ for the table. This choice includes
integral targets that admit only fractional representations.

Take $\mathcal W=H\cap(\mathcal D\times\{1\})$. Adding six times
the symmetric hull of the augmented columns to $\mathcal W$ keeps
the result within a constant dilation of $\mathcal D\times[-1,1]$.
Project onto $\dim H$ coordinate axes so that the projection is
injective on $H$. This preserves normalized volume, and the
projected lattice has covolume at least one. Hence the volume term
is $O_D(M)$. With at most $M$ distinct sources and $KM$ candidate
flips, the total time is $\Ot(KM)\poly(\cB)$.

\paragraph{Breaking ties in the auxiliary LP.}
The zero-cost source columns may violate the independence
hypothesis of Theorem~\ref{kp:atlas}. We apply a secondary perturbation only in this LP.
Let $D_{\rm cost}$ clear the primary cost denominators and let
$\Delta_{\rm basis}$ bound the absolute basis determinants in the
working lattice. By Cramer's rule, distinct primary objective
values at vertices for the same integral target differ by at least
$1/(D_{\rm cost}\Delta_{\rm basis}^2)$. A perturbation of total
magnitude below $1/(2D_{\rm cost}\Delta_{\rm basis}^2)$ therefore
preserves primary optimality. After clearing denominators, apply
the identifier perturbation of~\cite[Section~3.2]{CLMZip} to the
augmented columns, using rank $\dim H$ and determinant bound
$\Delta_{\rm basis}$. Increasing its dyadic denominator to meet
the bound above takes only polynomially many bits.

We request the primary cost and $\sum_\alpha\lambda_\alpha d_\alpha$
as additive totals. The primary costs share the denominator
$D_{\rm cost}$, and the offsets are integral in the request lattice. We prepare the corresponding
prefix sums when sorting the candidates and sources. Each entry
stores these totals and a pointer to the compressed witness for $y$.

\subsection{Passing a query to the next pool}\label{E:sec9}

Make an offer only when both certificates exist. Convert their
bounds to stored coordinates, take the minimum, and round down
to the common dyadic grid of $1/2$ and the perturbed costs.
By induction, every required allowance $s_\alpha-c^\ast(Y)$ lies
on this grid and meets both bounds. Hence rounding preserves (A).
Conditions (B) and (C) follow from
\eqref{kp:invariant} and~\eqref{kp:donor}.

Among offers for the same target, we keep the largest allowance
and both of its records. Only the integral record is needed to
recover counts.

In a thin or rank-loss step we test the displacement of the
tight labels against $\mathcal L_v\cap\max\{3,r\}R_v$ and fix
all other labels with columns outside $\mathcal L_v$ at their
preferred endpoints. We use the lattice $\Lambda_I\cap\mathcal L_v$
and restrict offers to the prescribed translate of
$(1+3\dim\mathcal L_v)R_v$~\cite[Lemma~7.1, Eqs.~(7.4)--(7.5)]{CLMZip}.

A deep anchor issues at most one transfer, in the parent lattice,
on the complement of the chosen child pool. For a lift, the
recursion enumerates the allowed heights over each residual target
and gives each height the same allowance and both records
\cite[Proposition~7.4, Eq.~(7.10)]{CLMZip}. In every branch we
restrict offers to the prescribed window, test membership in the
child span and lattice, and retain only queries with positive gap
\cite[Section~8.2]{CLMZip}. We charge the auxiliary LP even when
no query survives.

\section{Integral tables with linear range}\label{lin:proof}

After adjusting for the supporting price, we can keep scores in
an interval of width $O(1+g)$. For large $g$, a block of this
length at every lattice point would be too costly. We show how
the extra slack labels let many points share one block.

\subsection{A direction for unused budget}\label{lin:direction}

\paragraph{How much slack can an optimum use?}
At an anchor with gap $g\ge1$, combine the outside record $X$
with a fractional optimum $Z$ at $t_v$. Since
$c^\ast(Z)=s_v-g$, equations~\eqref{kp:nonneg}
and~\eqref{kp:invariant} give
\[
       h_X(b_I(t_v))+p(Z)\ge V-\tfrac12+g .
\]
Undo the complements. Across $X$ and $Z$, let $U_{\rm wt}$ denote
the weight added by the extra slack runs and $U_{\rm disp}$ the
profit discarded by the extra disposal run. Deleting all slacks
leaves fractional counts $y$ satisfying~\eqref{kp:counts}.
By~\eqref{kp:join}, we have
\[
 p(y)\ge V-\tfrac12+g+U_{\rm disp},\qquad
 w(y)\le C+\tfrac12-g-U_{\rm wt}.
\]
The rounded greedy prefix is fractionally optimal at its own
weight, which exceeds $C-w_{\max}$ whenever a test is needed.
Since $p(y)>p_{\rm floor}$, the selection $y$ must weigh more
than the prefix. Combining this with
$p(y)\le F(C)\le p_{\rm floor}+p_{\max}$ gives
\begin{equation}\label{lin:unused}
       U_{\rm wt}<w_{\max},\qquad g+U_{\rm disp}<p_{\max}.
\end{equation}

\begin{lemma}[A direction in the request box]\label{lin:axis}
Consider a request with gap $g\ge2048H_0$ and sufficiently large
$w_{\max}+p_{\max}$. Suppose the earlier transfers satisfy
\eqref{kp:donor} and~\eqref{kp:invariant}. The request lattice
contains a vector $\omega$ satisfying
\[
 \pi(\omega)=1,\qquad
 \abs{\operatorname{price}_v(\omega)}\le 3,\qquad
 t\omega\in\mathcal D\quad\text{for }|t|\le\max\{1,g/16384\}.
\]
\end{lemma}

\begin{proof}
Trace the winning offers back to the root. Since the parent's
working costs are nonnegative,~\eqref{kp:donor} bounds the child's
gap by $(1+\gamma)$ times the parent anchor's gap. Rounding the
allowance down and adding an equality preserve this bound.
By~\eqref{lin:scales}, each ancestor anchor $a$ has gap $g_a>g/2$.
Track the unit disposal run and weight runs of all dyadic sizes
\[
              1\le s\le g/(2048H_0)\le g_a/(1024H_0).
\]
All these sizes are present at the root by~\eqref{lin:unused}.

We prove inductively that each tracked run retains at least
$32(w_{\max}+p_{\max})$ copies. At every anchor $a$, the weight
and disposal columns in their original signs are $s\omega_a$
and $-\omega_a$ for a common direction with $\pi(\omega_a)=1$.
At the root all copies are present and $\omega_a=1$.

Suppose the claim holds at $a$. By~\eqref{lin:unused}, neither
unit run is exhausted at a fractional optimum. Increasing an
unfilled copy has nonnegative reduced cost.
In the original signs, the cost derivatives are within $1/8$ of
zero for unit weight and within $1/8$ of one for disposal. Since
the two unit columns point in opposite directions, we obtain
$\abs{\operatorname{price}_a(\omega_a)}\le3$, and each tracked
label has absolute reduced cost at most $6s$, with $s=1$ for disposal.

For each tracked size $s$, form two fractional assignments from
the same optimum. Add $H_j$ weight copies of size $s$ to one
and $H_js$ disposal units to the other. Both runs have enough
unused copies by~\eqref{lin:unused} and $H_js\le g_a/1024$.
The two targets differ from the anchor by $\pm H_js\omega_a$,
and the combined cost increases by at most
$H_j/8+(9/8)H_js\le2g_a$. Since $s\omega_a$ is a column,
the displacement also meets the clipping constraint. Thus
$H_js\omega_a\in S_a$ by Section~\ref{kp:coordinates}.

In a thin step, convexity and $H_j\ge1$ give
$s\omega_a\in S_a\cap\Lambda_I\subseteq\mathcal L_a$.
Hence $H_js\omega_a\in R_a$. Symmetry at size one covers the
disposal column. All tracked copies except possibly the tight
labels survive.

In a deep step, $6s\le g_a/(128k_0)$, so every tracked label is
cheap. Each tracked run has more than $3k_0$ identical columns
and hence generates the same lattice after any $3k_0$ deletions.
It therefore belongs to the core. A proper lattice restriction
keeps the entire run, and a lift removes at most $k_0+\nu$
tracked labels in total (Section~\ref{kp:branches}).

At a lift, apply~\eqref{lin:shear} in the original signs. The
heights of equal columns differ by at most $4F_D/\nu<1$, and
the sum of the heights of opposite columns has the same bound in
absolute value. By integrality, the heights agree or are opposite,
respectively. For consecutive weight sizes, the common heights obey
\[
                  |z_{2s}-2z_s|\le6F_D/\nu<1 .
\]
Thus doubling the weight doubles the integer height. The new
direction $(\omega_a,z_1)$ still projects to
one on the original row. A basis change preserves these identities.

On any path prefix, at most
$\ell_{\max}(D+k_0+\nu)=o(w_{\max}+p_{\max})$ copies are lost.
At least half of each tracked run survives, completing the induction.

At the final anchor both kinds of boxes contain the segments with
endpoints $\pm H_js\omega_v$. Size one gives radius at least one.
The largest tracked size exceeds $g/(4096H_0)$, so $H_j\ge H_0/4$
gives the claimed radius along $\omega_v$.
\end{proof}

We find $\omega$ by following the extra unit weight column
through restrictions and lifts, using the views of Section~\ref{kp:tools}.

\subsection{One score at each lattice point}\label{lin:table}

When $g<2048H_0$, we add positions exactly. When $g\ge2048H_0$,
we also allow a sum of $x-\rho\omega$ at position $x$ for any
integer $\rho\ge0$. By Lemma~\ref{lin:axis}, this leaves $\rho$
units of budget unused in the original row. These savings add
across updates, so both rules preserve the projection inequality
in~\eqref{lin:record}.

To avoid reusing a label, we color the candidate flips and allow
at most one flip per color. The following family of colorings
separates every required set of flips.

\begin{lemma}[Separating the flips]\label{lin:color}
Number the $T\ge1$ candidates from zero and set
$t=K^2\ceil{\log_2(2T)}$. For each modulus $q=t+1,\ldots,2t+1$,
color each identifier by its residue modulo $q$. For every set of
at most $K$ identifiers, some modulus gives them distinct colors.
\end{lemma}
\begin{proof}
Let $P$ be the product of the absolute pairwise differences
among the chosen identifiers, with the empty product equal to one.
If every modulus caused a collision, each would divide $P$. Then
\[
 P\int_0^1 x^t(1-x)^t\,dx
   =\sum_{j=0}^t(-1)^j\binom tj\frac{P}{t+j+1}
\]
would be a positive integer. Yet $P\le T^{\binom K2}<4^t$ and
$x(1-x)\le1/4$, a contradiction.
\end{proof}

Initialize the table with $h_\alpha$ at $-d_\alpha$, keeping the
maximum at each position. This suffices if there are no candidates.
Otherwise, start each coloring in Lemma~\ref{lin:color} from this
table and process one color at a time.

Either skip the color or combine a previous entry with a single
flip of this color, adding its profit change to the score.
At each position in $\mathcal D$, maximize over these choices
and trim the result as described below. New entries become
available only at the next color. The single convolution in
Section~\ref{lin:blocks} considers every exact sum of two positions.

\paragraph{Keeping the scores in a short interval.}
At position $x$, discard the entry if the maximum score $a$
satisfies
\[
          a+\operatorname{price}_v(x)-h_v < -g-2 .
\]
Otherwise, keep the pointer to the maximizing choice and store
\[
             \min\{a,\floor{h_v-\operatorname{price}_v(x)+g+2}\}.
\]

\begin{lemma}[Preservation under trimming]\label{lin:trim}
Every finite entry satisfies~\eqref{lin:record}. Fix a required
removal from source $\alpha$ and a coloring that separates its
flips after copy replacement. For each prefix $S$ of these flips
in color order, the score stored at its exact position is at least
$h_\alpha+\sum_{i\in S}\Delta p_i$.
\end{lemma}
\begin{proof}
Each transition uses at most one label of a new color, so its
labels remain distinct. Both position rules preserve the projection
inequality, and trimming can only lower the score. This proves
\eqref{lin:record} by induction.

For the lower bound, let $\theta_\alpha,\theta_v\in[0,1)$ be the
rounding increments in~\eqref{lin:source}. The definitions of
working allowances and costs give
\begin{align*}
 h_\alpha-\operatorname{price}_v(d_\alpha)-h_v
    &=\bar s_\alpha-g+\theta_\alpha-\theta_v,\\
 \Delta p_i+\operatorname{price}_v(\bar\va_i)
    &=-\bar c_i\ \pm e_i .
\end{align*}
In the second identity the sign is the orientation of the flip.

The working cost of a prefix lies between zero and
$\bar s_\alpha\le(1+\gamma)g$, and the absolute perturbations
sum to less than $1/8$. Thus, for a prefix $S$ at its exact
position $x=-d_\alpha+\sum_{i\in S}\bar\va_i$, the identities give
\[
 -g-2\le
 h_\alpha+\sum_{i\in S}\Delta p_i
             +\operatorname{price}_v(x)-h_v
 \le g+2.
\]
The empty prefix gives the initial source bound. If a better
choice replaces a prefix, it uses only earlier colors, leaving
the next required flip or skip available. Each exact prefix
position lies in the box. Maximization there gives at least the
required score, and neither cutoff can lower it below that score.
This proves the induction, including the case of no flips.
\end{proof}

The bound $K$ applies to the required flips in filtering and
coloring. A recovered choice may contain more than $K$ labels.

At the position for $u$, take the largest final score $a$ over
all colorings. Discard $u$ if no score is finite. For each
required removal $Y$, Lemma~\ref{lin:trim} and the copy
substitution give
\[
             p(Y_0)+a\ge h_\alpha+p(Y).
\]
By~\eqref{lin:record}, an integral selection certifies the left
side. This proves~\eqref{kp:ceiling} and completes the induction
over transfers, since Lemma~\ref{lin:axis} uses only certificates
from earlier transfers.

\subsection{A bounded monotone convolution for one color}\label{lin:blocks}

\begin{lemma}[Cost of one color]\label{lin:update}
Each update uses one bounded monotone convolution. Each input has
range less than its length. The combined length is $O_D(M)$ for
$g\ge2048H_0$ and $O_D(M(1+H_0))$ otherwise. Up to bit factors,
the time to construct the inputs and read the outputs is linear
in the combined length plus the number of flips of this color.
\end{lemma}
\begin{proof}
The left input encodes scores from the previous table, and the
right input encodes profit changes for flips of the current color.
We use block numbers to enforce exact addition and offsets within
each block to allow unused budget.

\paragraph{One budget coordinate.}
For a large gap, choose an axis $j$ minimizing
$\Delta_j/|\omega_j|$ among those with $\omega_j\ne0$, where
$\Delta_j$ is the box half-width. Reflect this axis if necessary
so that $\omega_j>0$. Each position $x$ has a unique representation
\begin{equation}\label{lin:coords}
 x=b\omega+z,\qquad b=\floor{x_j/\omega_j},\qquad
             0\le z_j<\omega_j .
\end{equation}
Here $b$ records the budget and $z$ is the tuple to be matched
exactly. For the left input and the target, use this canonical
representation. For each flip in the right input, include both
the canonical representation and $(b+1,z-\omega)$. We permit a
pair at target $(b,z)$ precisely when
\begin{equation}\label{lin:add}
 z_{\rm left}+z_{\rm right}=z,\qquad
 b_{\rm left}+b_{\rm right}\le b .
\end{equation}
Adding two canonical residues on axis $j$ produces at most one
carry, which the second representation absorbs. Thus every exact
sum is available. Conversely, any permitted pair sums to the target
minus $(b-b_{\rm left}-b_{\rm right})\omega$, as the budget rule
allows. Each update takes only one right entry, so it cannot
select a flip twice.

Set $b_{\max}=\ceil{\Delta_j/\omega_j}+2$. All budget coordinates
have magnitude at most $b_{\max}$, and the tuples satisfy
$-\omega_j\le z_j<\omega_j$ and $|z_i|\le4\Delta_i$ for $i\ne j$.
Indeed, $(\Delta_j/\omega_j)|\omega_i|\le\Delta_i$ by the choice
of $j$, and $|\omega_i|\le\Delta_i$ by Lemma~\ref{lin:axis}.
Counting tuples gives the first bound below on the size of the
grid. The second follows from the radius bound in Lemma~\ref{lin:axis}.
\[
 O_D\left(\omega_j\prod_{i\ne j}(1+\Delta_i)\right)
       =O_D\left(\frac{M}{1+b_{\max}}\right),\qquad
             g\le16384 b_{\max}.
\]
For a small gap, set $b=b_{\max}=0$ and $z=x$ and use a single
representation. Then~\eqref{lin:add} requires exact vector
addition. This case includes rank zero.

\paragraph{Integer scores.}
We adjust each score by the price of its tuple $z$. The sum of
these prices is fixed at a given target, even if the pair leaves
budget unused. At $(b,z)$, we encode a left score $a$ and a
right profit change $\Delta p_i$ by the integers
\begin{align*}
 \text{left integer}&=\floor{2(a+\operatorname{price}_v(z)-h_v)},\\
 \text{right integer}&=\floor{2(\Delta p_i+\operatorname{price}_v(z))}.
\end{align*}
Before doubling, the left expression has magnitude at most
$g+2+3b_{\max}$ by trimming and Lemma~\ref{lin:axis}. The cost
filter gives a bound of $2g+1+3b_{\max}$ on the right. Only the
large-gap case uses the price bound along $\omega$.

Fix a target tuple $z$ and let $a_{\rm sum}$ be the proposed
integer score before trimming. The two encoded integers sum to
\begin{equation}\label{lin:decode}
 2a_{\rm sum}+\floor{2(\operatorname{price}_v(z)-h_v)}-\epsilon',
                    \qquad \epsilon'\in\{0,1\}.
\end{equation}
Doubling ensures that a one-unit gain in $a_{\rm sum}$ outweighs
the rounding loss of at most one. Subtract the common floor,
divide by two, and round up to recover the score exactly, even
if it is negative. Trim only after decoding.

\paragraph{Placing the tuples in blocks.}
To obtain block numbers, subtract the lower corner of the tuple
grid once from each input tuple and twice from each output tuple.
If the translated input coordinate $i$ ranges from zero to $U_i$,
use radix $2U_i+1$ and reject output digits outside $[0,2U_i]$.
Adding two input digits never produces a carry, so the input block
numbers sum to the target block number exactly when the tuples
satisfy the equality in~\eqref{lin:add}. Each input has
$\prod_i(2U_i+1)$ blocks, including unused blocks. This count is
$O_D(M/(1+b_{\max}))$ because doubling the digit ranges increases
their product by a factor of at most $2^D$. The empty product is one.

For both the block length and the score increase from one block
to the next, use
\[
                 L_{\rm block}=128\ceil{1+g+b_{\max}} .
\]
The encoded integers have magnitude at most $L_{\rm block}/8$.
Place each integer at offset $b+b_{\max}$ in its block. Take the
maximum at each occupied offset, then prefix maxima within each
block, retaining a pointer to each maximizing entry. Fill
infeasible prefixes, including empty blocks, with $-L_{\rm block}/2$.

Finally, add $s L_{\rm block}$ to every entry of block $s$,
numbering the blocks from zero. Before this shift, all values
lie in $[-L_{\rm block}/2,L_{\rm block}/8]$. The shift therefore
makes each input nondecreasing across block boundaries and keeps
its range below its length. Subtract the first entry of each
array from all its entries and call the convolution algorithm once.

For a target $(b,z)$ in output block $s$, read the value at
\[
                  s L_{\rm block}+2b_{\max}+b .
\]
Add back the two centering offsets and subtract $s L_{\rm block}$.
The input block numbers sum to $s$ unless the offsets produce a
carry, in which case they sum to $s-1$ and the pair contributes
at most $-3L_{\rm block}/4$. At block sum $s$, a pair using an
infeasible prefix contributes at most $-3L_{\rm block}/8$.
Every genuine pair contributes at least $-L_{\rm block}/4$, so we
reject exactly the values below this threshold.

The prefix maxima enforce the budget inequality. Any pair with
$b_{\rm left}+b_{\rm right}\le b$ can increase its offsets to sum
to $2b_{\max}+b$ without leaving either block, since this sum is
less than one block length. Conversely, the stored prefix
representatives can only decrease the offsets. Thus the lookup
implements precisely~\eqref{lin:add}. Decode the proposed score
using~\eqref{lin:decode} and compare it with the score for skipping
this color.

Multiplying the block count by the block length gives a combined
input length per update of
\[
       O_D\left(M\,\frac{1+g+b_{\max}}{1+b_{\max}}\right)
       =
       \begin{cases}
          O_D(M),& g\ge2048H_0,\\
          O_D(M(1+H_0)),&g<2048H_0 .
       \end{cases}
\]
Each flip creates at most two records. The remaining work consists
of scanning the arrays and performing one lookup at each of the
$M$ sites, which gives the stated time bound.
\end{proof}

\section{Recovery and running time}\label{kp:proofs}

\subsection{Tracing the successful choices}\label{lin:finish}

By~\eqref{lin:source}, later transfers need only the stored
allowance, so recovery can wait until the search succeeds.
For each finite entry, record the maximizing operation before
trimming. Save the inputs, prefix representatives, and output
indices of each convolution.

Trace the operations backward from the successful query. A skip
points to the previous entry. For a convolution, scan the indicated
diagonal for a maximizing pair. The left prefix representative
identifies the preceding entry and the right one the chosen label.
We visit each update at most once, so the total scan time is
linear in the total input length.

For each signed run, use the parent's price and the views of
Section~\ref{kp:tools} to count preferred endpoints in the parent
and the retained pool. Subtract to obtain the counts on removed
labels, then adjust for prescribed and selected flips. If a deep
anchor returns a solution directly, round down the basic remainder
and fill the deficit with a subset of the at most $k_0$ reserve
labels~\cite[Lemmas~7.3 and~E.8]{CLMZip}. The work bound
in~\cite[Proposition~7.4]{CLMZip} includes this recovery.

By Lemma~\ref{kp:path}, the path has
$O_\delta(\log(w_{\max}+p_{\max}+2))$ edges, so scanning the runs
once per edge adds only a logarithmic factor to the input term.
Undo the orientations, recover the counts by~\eqref{kp:counts},
remove all slacks, and check the original weight and profit.

\subsection{Total length of the calls}\label{lin:mass}

\begin{lemma}[Total length]\label{lin:length}
Suppose all convolution replies are exact. For every fixed
$\eta>0$, the calls over the entire search satisfy
$\sum_i N_i=\Ot_\eta((w_{\max}+p_{\max})^{1+\eta})$, where $N_i$
is the length of one input to call $i$. All remaining work takes
$\Ot_\eta(n+1+(w_{\max}+p_{\max})^{1+\eta})\poly_\eta(\cB)$ time.
\end{lemma}
\begin{proof}
The number of candidates is polynomial in $w_{\max}+p_{\max}$.
Hence the $\Ot(K^2)$ moduli in Lemma~\ref{lin:color} use
$\Ot(K^4)$ colors altogether. Grouping candidates once per modulus takes
$\Ot(K^3M)$ time. Summing Lemma~\ref{lin:update} over all colors
gives total length $\Ot(K^4(1+H_0)M)$ per request. Up to bit
factors, this also covers array construction, recovery scans, and
the fractional table.

We sum over all requests at all profit thresholds, including those
that produce no surviving query. By~\eqref{kp:work} and~\eqref{lin:scales},
\begin{equation}\label{lin:total}
 \sum_i N_i
 \le \Ot\left(K^4(1+H_0)\sum_{\rm requests}M\right)
 =\Ot\bigl((w_{\max}+p_{\max})^{1+6\delta+\varkappa}\bigr).
\end{equation}
Apart from root preparation and recovery, the work outside
transfers has exponent $1+2\delta+\varkappa$. Choosing
$6\delta+\varkappa<\eta$ gives both bounds, since we can evaluate
prices and translations exactly with polynomially many bits.
Below the fixed cutoff of Lemma~\ref{lin:axis}, the compressed
instance has bounded size, so we can solve it by enumeration.
\end{proof}

\subsection{Padding and error probability}\label{lin:errors}

The updates in Lemma~\ref{lin:update} already produce inputs of
equal length and linear range. We use the following padding rule
to change the input alphabet and to amplify the success probability.

\begin{lemma}[Padding]\label{lin:padding}
One call to the algorithm of Definition~\ref{lin:primitive}
computes the convolution of any two nonempty nondecreasing integer
arrays. The length of each padded input is the maximum of the two
original lengths and the two ranges.
\end{lemma}
\begin{proof}
Subtract each array's first entry and repeat its last entry to
reach the desired length. On an original diagonal, replace any
padded index by the last original index. The value stays the same
and the index sum can only decrease. Increase the indices within
their original intervals to restore the sum. By monotonicity,
this can only improve the value. Thus no padded pair beats the
original maximum. Restore the two offsets on the original diagonals.
\end{proof}

\paragraph{Positive error probability.}
The probability that the algorithm returns an entirely correct
array may be less than one half. To amplify success, we extract
candidate pairs and check their sums directly. This also works
when earlier replies determine later calls.

\begin{lemma}[Amplifying value queries]\label{kp:amplify}
Suppose the algorithm of Definition~\ref{lin:primitive} has
exponent $\beta$ and error bound $p_{\rm err}$ with
$0<p_{\rm err}<1$. Suppose also that the total number of output
entries in every exact execution is polynomial in
$w_{\max}+p_{\max}$. For each fixed positive integer $r$, we can
simulate all calls so that the probability of any incorrect reply
is at most $p_{\rm err}$. Each length-$N$ call takes
$\Ot_{r,p_{\rm err}}(N^{\beta(1+1/r)})$ time, up to logarithmic
factors in $w_{\max}+p_{\max}+2$.
\end{lemma}
\begin{proof}
Handle $N=1$ directly. Otherwise write each first index $i$ in $r$
digits to base $q=\ceil{N^{1/r}}$, with digit $d_h(i)$ in position
$h$. For each $s=0,\ldots,\ceil{\log_2 N}$, include each first
index in a set $S$ independently with probability $2^{-s}$. Use
the same set in all $r$ calls of a trial. For digit $h$ use
\begin{align*}
 A_h[i]&=2q(A[i]+i)+\mathbf 1_{\{i\in S\}}(q+d_h(i)),\\
 B'[j]&=2q(B[j]+j).
\end{align*}
The extra digit term is less than $2q$, so both arrays are
nondecreasing. Their ranges are $O(qN)$. Apply Lemma~\ref{lin:padding}
to each digit and restore the offsets before decoding.

On diagonal $k$, every pair receives the same linear term $2qk$.
The digit term cannot compensate for a loss of one in the original
integer sum. Thus, if $S$ contains exactly one maximizing first
index, that index wins for every digit. When the replies are
correct, we recover its digits by subtracting $q$ from each
residue modulo $2q$. Discard malformed answers, invalid digits,
and indices outside either input. On each diagonal, start with
any legal pair, evaluate the original sum for each legal pair
we decode, and keep the largest verified sum. Even an incorrect
reply cannot make this value exceed the true maximum.

If a diagonal has $t$ maximizing first indices, sampling at rate
$2^{-\ceil{\log_2 t}}$ isolates one with probability at least
$1/(2\mathrm e)$ by the binomial formula. Conditional on the
sampled set, fresh independent randomness makes all $r$ replies
correct with probability at least $(1-p_{\rm err})^r$.
Repeating each rate $O_{r,p_{\rm err}}(\log(w_{\max}+p_{\max}+2))$
times reduces the probability of missing the maximum on a given
diagonal below $p_{\rm err}$ divided by the polynomial bound on
the number of output entries.

Until the first failure, the search follows an exact execution.
The estimate holds conditional on all earlier replies being
correct, so a union bound over the possible positions of the first
failure proves the claim. Each trial uses $r$ calls of length
$O(qN)$ and linear time to check pairs, giving the stated bound.
\end{proof}

\subsection{The one-capacity bound}

\begin{proof}[Proof of Theorem~\ref{E:main}]
With exact replies, the transfers of Sections~\ref{E:certs}
and~\ref{lin:proof} satisfy the conditions of
Theorem~\ref{kp:decision}. Binary search returns the counts for
the largest successful threshold, or the original rounded prefix
if no higher threshold succeeds. Since $\beta\ge1$,
Lemma~\ref{lin:length} gives
\[
 \sum_i N_i^\beta\le\left(\sum_i N_i\right)^\beta
 =\Ot\bigl((w_{\max}+p_{\max})^{(1+\eta)\beta}\bigr).
\]
For a Las Vegas algorithm, every execution receives exact values.
Use fresh randomness for each call and sum the conditional
expected costs.

If calls can err,~\eqref{lin:total} supplies the polynomial bound
required by Lemma~\ref{kp:amplify}. The simulation replaces
$\beta$ by $\beta(1+1/r)$. Cap time and storage at the bounds for
exact executions, rounding the exponents up to rational numbers
within the available slack. We can exceed a cap only after an
incorrect reply, so these caps add no failure probability.
Choose $r$ large enough and then $\eta$ small enough that
$(1+\eta)\beta(1+1/r)<\beta+\eps$. The remaining slack absorbs
any subpolynomial overhead.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{E:explicit}]
Jin, Park, Saha, and Xu~\cite[Theorem~3]{JPSX26} compute bounded monotone
convolution with linear range in deterministic time $N^{3/2+o(1)}$.
To use the alphabet $\{1,\ldots,N+1\}$, extend each input to
length $N+1$ by repeating its last entry as in
Lemma~\ref{lin:padding}, then add one to every entry.
For the Las Vegas bound, use~\cite[Appendix~B, Theorem~43]{BDP24}
with range $N$. Applying Theorem~\ref{E:main} in each case proves
the corollary.
\end{proof}

\clearpage
\appendix
\renewcommand{\sectionmark}[1]{\markboth{Appendix \thesection}{Appendix \thesection}}
\renewcommand{\subsectionmark}[1]{\markright{Appendix \thesection}}

\section{Several capacity constraints}\label{E:multidim}

We prove Theorem~\ref{E:multi} by giving two algorithms. The first
uses bounded monotone convolution with $d$ equations. The second adds a
profit equation and uses Boolean convolution.

\subsection{Preparing the two searches}

In the preprocessing of Section~\ref{E:model}, zero weight means
the zero vector. Add a bounded slack to each row and use
Lemma~\ref{kp:grouped} to find a basic fractional optimum of profit
$F(C)$. At most $d$ item counts are fractional, so rounding down gives
a profit $p_{\rm floor}$ satisfying $F(C)-p_{\rm floor}\le d p_{\max}$.
Again we test only $p_{\rm floor}<V\le\floor{F(C)}$.

For each test, use $C_j$ copies of $(\mathbf e_j,0)$ to fill unused
capacity in coordinate $j$ and $\sum_i u_ip_i$ copies of $(0,-1)$
to discard excess profit. In either search, find a basic optimum
for the $k$ equations or reject the threshold if infeasible.
With at most $(2(w_{\max}+p_{\max})+1)^k$ signed columns, compression
by Lemma~\ref{kp:kernel} takes
$\Ot_k(n+(w_{\max}+p_{\max})^k)\poly(\cB)$ time.

Add any extra runs specified below, then orient each column so
that its first nonzero coordinate is positive. Record the fixed
translations and apply Lemma~\ref{kp:objective}. The bounds
in~\eqref{kp:work} and Section~\ref{kp:branches} apply with
constants depending on $k,\delta,\varkappa$.

\subsection{Combining weight and profit in each row}

Write $\mathbf 1$ for the vector of $d$ ones. Take $k=d$ and impose
\[
   w+p\mathbf 1=C+V\mathbf 1,\qquad -p<-V+\tfrac12.
\]
Slacks extend any feasible packing of profit at least $V$ to
totals $(C,V)$. Conversely, integrality gives $p\ge V$ and hence
$w\le C$ componentwise. After compression, add $64d(w_{\max}+p_{\max})$
copies of $(s\mathbf 1,0)$ for each power of two $s\le w_{\max}+p_{\max}$
and $64d(w_{\max}+p_{\max})$ copies of $(0,-1)$.

\paragraph{The recovery score.}
Let $\chi_I(t)$ recover the vector $w+p\mathbf1$ and put
\[
 b_I(t)=C+V\mathbf1-\chi_I(t),\qquad
 h_X(b)=\min\left\{p(X),\,\min_{1\le j\le d}(b_j-w_j(X))\right\}.
\]
Here $w_j(X)$ is the total weight in coordinate $j$.
A score $h$ guarantees $p(X)\ge h$ and $w(X)\le b-h\mathbf1$,
so~\eqref{kp:join} holds in every coordinate. At an exact split,
$b_J(u)=b_I(t_\alpha)+w(Y)+p(Y)\mathbf1$. Hence
\eqref{kp:invariant}--\eqref{kp:ceiling} hold unchanged, with the
projection inequality in~\eqref{lin:record} read componentwise.
At a fixed column, increasing the profit decreases the weight in
every coordinate, so the copy filter remains valid.

\paragraph{Availability of slack.}
We use dual prices in place of the greedy prefix
in~\eqref{lin:unused}. For $g\ge1$, removing the slacks gives
\[
 p(y)\ge V-\tfrac12+g+U_{\rm disp},\qquad
 w(y)\le C-(g-\tfrac12+U_{\rm wt})\mathbf1 .
\]
Here $U_{\rm wt}$ is the common extra weight in each row.
Let $\mu_j$ be optimal nonnegative dual prices for the capacity LP.
By complementary slackness, $p_i=\sum_j\mu_j w_{ij}$ for every
fractional item count.

At most $d$ counts were rounded down. Combining the resulting
bound on the lost profit with the supporting inequality at $C$ gives
\begin{align*}
 U_{\rm disp}+U_{\rm wt}\sum_j\mu_j+
 (g-\tfrac12)\Bigl(1+\sum_j\mu_j\Bigr)
 &\le F(C)-V\\
 &\le F(C)-p_{\rm floor}-1\\
 &\le\min\left\{d p_{\max},\,d w_{\max}\sum_j\mu_j\right\}-1.
\end{align*}
The last bound forces $\sum_j\mu_j>0$. Thus $U_{\rm wt}<d w_{\max}$
and $g+U_{\rm disp}<d p_{\max}$.

For sufficiently large $w_{\max}+p_{\max}$, we have $H_0\ge d$,
so all dyadic sizes up to $g/(2048H_0)$ are available. Starting
at $\omega=\mathbf1$, the induction in Lemma~\ref{lin:axis} retains
at least $32d(w_{\max}+p_{\max})$ copies per tracked run. The cost
estimates, branch tests, and doubling of heights use only $s\omega$
and $-\omega$, giving the same radius and price bounds.

Since $\pi(\omega)=\mathbf1$, a single step saves one unit of
\emph{every} capacity. Section~\ref{lin:blocks} still needs only
one budget coordinate. All others match exactly, and the fractional
LP works at any fixed rank.

Substituting~\eqref{kp:work} with $k=d$ into the first inequality
of~\eqref{lin:total} gives total input length
$\Ot((w_{\max}+p_{\max})^{d+(d+5)\delta+\varkappa})$.
Choose $(d+5)\delta+\varkappa<\eta$. The proof of
Theorem~\ref{E:main} then gives exponent $d\beta+\eps$.
If calls can err, take $r$ large enough and $\eta$ small
enough that $(d+\eta)\beta(1+1/r)<d\beta+\eps$ when applying
Lemma~\ref{kp:amplify}.

\subsection{An exact profit row}\label{E:multifeas}

Take $k=d+1$ and require $(w,p)=(C,V)$ using only the original
unit slacks. With raw cost zero, the same nonnegative
perturbations, and initial allowance $1/2$, every integral
solution of the equations passes the strict test.

Keep an outside assignment whose vector is $(C,V)$ minus the
projected target, with allowance at most $1/2$. An exact split
preserves this identity by addition and gives
$s_\alpha-c^\ast(Y)\le s_\alpha\le1/2$. Thus the integral certificate
can use the upper bound $1/2$ at every attainable vector. Combine
it with the fractional certificate as in Section~\ref{E:sec9}.
Any terminal completion restores all equations, including the
profit row.

\paragraph{Boolean convolution.}
Use the candidates of Section~\ref{kp:candidates} and the colorings
of Lemma~\ref{lin:color}. Mark the sites $-d_\alpha$ as reachable.
For each color, retain the previous sites and add every sum of such
a site and one flip of this color. Restrict the result to
$\mathcal D$. No score trimming is needed.
A separating coloring preserves every exact prefix. Conversely,
each reachable site has the specified sum with distinct labels.
At a lift, check reachability on the old projection before testing
the new height.

Shift coordinate $i$ by $\Delta_i$ on input and $2\Delta_i$ on
output. Radices $4\Delta_i+1$ encode sums without carries in arrays
of length $O_D(M)$. Multiplying the two indicator polynomials takes
$\Ot_D(M)$ time, since each coefficient counts at most $O_D(M)$
pairs. Save the inputs and one arbitrary label per occupied flip
position within each color. As in Section~\ref{lin:finish}, scanning
one diagonal per winning update recovers the predecessor and flip.

\begin{proof}[Proof of Theorem~\ref{E:multi}]
The $\Ot(K^4)$ Boolean updates, candidate filter, and fractional
certificate cost $\Ot(K^4M)\poly(\cB)$ per request. By~\eqref{kp:work}
with $k=d+1$, the deterministic exponent is $d+1+(d+5)\delta+\varkappa$.
Choose $(d+5)\delta+\varkappa<\eps$. Both searches recover counts
by tracing one path and scanning the original runs, preserving the
additive input term. Taking the smaller of $d\beta+\eps$ and
$d+1+\eps$ proves the theorem.
\end{proof}

\clearpage
\phantomsection

\end{document}